\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\usepackage{xstring}
\newcommand{\rev}{e3256cc74e3b45cbe5b188d2f0a63e0e7fc7ab5976dd912c5fadf0c6be9969dd}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\card}[1]{\lvert#1\rvert}
\newcommand{\len}[1]{\lvert#1\rvert}
\newcommand{\one}{\mathtt 1}
\newcommand{\zero}{\mathtt 0}
\newcommand{\enc}{\mathrm{enc}}
\newcommand{\LS}{L_S}
\DeclareMathOperator{\rank}{rank}

\title{Support-restricted low-rank approximation is NP-hard already with error zero}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Support-restricted low-rank approximation with error zero}

\hypersetup{
  pdftitle={Support-restricted low-rank approximation is NP-hard already with error zero},
  pdfauthor={Yifeng Li},
  pdfsubject={We prove three statements on low-rank approximation of real matrices with prescribed zeros. For every real matrix, some set of at most k columns meets rows of total squared norm at least the sum of the k largest squared singular values. Approximation with support inside a prescribed pattern and prescribed lower bounds on the row norms under two bounded unfolding ranks is equivalent to weighted coverage by one rectangle. Deciding whether some real matrix that vanishes outside a given 0/1 pattern and has rows of squared norm at least 1 lies within squared Frobenius distance d of a matrix of rank at most r is NP-hard for every set of admissible d containing 0. All statements are proved in Lean 4.},
  pdfkeywords={low-rank approximation, support constraints, singular values, tensor unfoldings, NP-hardness, Turing machines, formal verification}
}

\setlist[enumerate]{label=(\alph*),align=left}

\begin{document}
\maketitle

\begin{abstract}
We prove three statements on low-rank approximation of real matrices with prescribed zeros. For every real matrix, some set of at most $k$ columns meets rows of total squared norm at least
the sum of the $k$ largest squared singular values. Approximation with support inside a prescribed
pattern and prescribed lower bounds on the row norms under two bounded unfolding ranks is equivalent
to weighted coverage by one rectangle. Deciding whether some real matrix that vanishes outside a
given $0/1$ pattern and has rows of squared norm at least $1$ lies within squared Frobenius distance
$d$ of a matrix of rank at most $r$ is NP-hard for every set of admissible $d$ containing
$0$. All statements are proved in Lean~4.
\end{abstract}


This note registers the three theorems of batch \texttt{B0104} of \cite{clarelab2026math}. They
concern the approximation of real matrices by matrices of low rank: a coverage bound for singular
values, an exact reduction to coverage by one rectangle when the zeros are prescribed and two
unfolding ranks are bounded, and NP-hardness with prescribed zeros. Each theorem below states exactly what its Lean
statement states.

\section{Statements}\label{sec:statements}

For finite sets $I$ and $J$, a matrix $W\in\R^{I\times J}$ and a row $i\in I$ we write
$\lVert W_i\rVert^2=\sum_{j\in J}W_{ij}^2$. The rank of a real matrix is its rank over $\R$.

\begin{theorem}[The sum of the $k$ largest squared singular values is at most the mass of the rows met by at most $k$ columns]\label{thm:sv}
Let $I$ and $J$ be finite sets, $W\in\R^{I\times J}$ and $k\in\N$. Let
$\sigma_1\ge\sigma_2\ge\dots$ be the square roots of the eigenvalues of $W^{\mathsf T}W$, in
decreasing order and repeated according to multiplicity, followed by zeros. There is a set
$B\subseteq J$ with $\card B\le k$ and
\[
  \sum_{l=1}^{k}\sigma_l^2\le\sum_{i\in I_B}\lVert W_i\rVert^2,
  \qquad I_B=\{i\in I : W_{ij}\ne0\text{ for some }j\in B\}.
\]
\end{theorem}

For finite sets $I,J,K$ and a matrix $M\in\R^{I\times(J\times K)}$, its two unfoldings are
$M^{(1)}\in\R^{(I\times K)\times J}$ and $M^{(2)}\in\R^{(I\times J)\times K}$ with
$M^{(1)}_{(i,k),j}=M^{(2)}_{(i,j),k}=M_{i,(j,k)}$.

\begin{theorem}[Support-restricted approximation with two bounded unfolding ranks is weighted coverage by one rectangle]\label{thm:rect}
Let $I,J,K$ be finite sets, $A\subseteq I\times(J\times K)$ and $a\colon I\to\R$ such that for
every $i$ with $a_i\ne0$ there is $t\in J\times K$ with $(i,t)\in A$. Let $r,s\in\N$ and
$D\in\R$. The following are equivalent.
\begin{enumerate}
\item There are $W,M\in\R^{I\times(J\times K)}$ with $a_i^2\le\lVert W_i\rVert^2$ for every
  $i\in I$, $W_{it}=0$ whenever $(i,t)\notin A$, $\rank M^{(1)}\le r$, $\rank M^{(2)}\le s$ and
  \[
    \sum_{i\in I}\ \sum_{t\in J\times K}(W_{it}-M_{it})^2\le D.
  \]
\item There are sets $B\subseteq J$ and $C\subseteq K$ with $\card B\le r$, $\card C\le s$ and
  \[
    \sum_{i\in I_{B,C}}a_i^2\le D,
    \qquad I_{B,C}=\{i\in I : (i,t)\notin A\text{ for all }t\in B\times C\}.
  \]
\end{enumerate}
\end{theorem}

\emph{Complexity.} As in batch \texttt{B0001} of \cite{clarelab2026math}, words are finite lists
over $\{\zero,\one\}$, with $\one$ for \texttt{true} and $\zero$ for \texttt{false} of Lean, $\len x$ is the length of $x$, and a language is a set of words. A map
$f$ from words to words is computable in polynomial time if a multi-stack Turing machine of Mathlib
computes it in polynomial time, with words encoded as lists. A language $L$ is in NP if there are
a polynomial $p$ with coefficients in $\N$ and a map $V$ from pairs of words to $\{\zero,\one\}$
computable in polynomial time, with pairs encoded as pairs of lists, such that $x\in L$ if and
only if $V(x,w)=\one$ for some word $w$ with $\len w\le p(\len x)$. A language $L$ is NP-hard if for
every language $L'$ in NP there is a map $f$ computable in polynomial time with $x\in L'$ if and
only if $f(x)\in L$, for every word $x$.

\emph{Instances.} For $m,n,r,d\in\N$ and $A\in\{\zero,\one\}^{m\times n}$ with rows and columns
indexed by $0,\dots,m-1$ and $0,\dots,n-1$, let
\[
  \enc(m,n,r,d,A)=\one^m\zero\,\one^n\zero\,\one^r\zero\,\one^d\zero\,
  A_{0,0}\cdots A_{0,n-1}A_{1,0}\cdots A_{m-1,n-1}.
\]
For $S\subseteq\N$ let $\LS$ be the set of the words $\enc(m,n,r,d,A)$ with $d\in S$ for which
there are $W,M\in\R^{m\times n}$ with $\lVert W_i\rVert^2\ge1$ for every row $i$, $W_{ij}=0$
whenever $A_{ij}=\zero$, $\rank M\le r$ and $\sum_{i,j}(W_{ij}-M_{ij})^2\le d$.

\begin{theorem}[Support-restricted low-rank approximation is NP-hard already with error zero]\label{thm:np}
For every set $S\subseteq\N$ with $0\in S$, the language $\LS$ is NP-hard.
\end{theorem}

\section{Earlier work}\label{sec:earlier}

\emph{\Cref{thm:sv}.} \cite[Theorem~1.3, p.~228]{DRVWVolume} states that if a set $S$ of $k$ rows
of a real matrix $A$ is drawn with probability proportional to the squared volume of the simplex
spanned by these rows and the origin, then the projection $\tilde A_k$ of $A$ to the span of $S$
satisfies $\mathbb E\lVert A-\tilde A_k\rVert_F^2\le(k+1)\lVert A-A_k\rVert_F^2$, where $A_k$
is a best approximation of rank $k$. \Cref{thm:sv} chooses at most $k$ columns deterministically and
bounds from below the mass of the rows they meet, where \cite{DRVWVolume} bounds
from above the distance of the matrix to the span of the chosen rows.

\emph{\Cref{thm:rect}.} New is the equivalence itself.

\emph{\Cref{thm:np}.} \cite[Theorems~1 and~2, p.~2]{GGWeighted} state, for the weighted low-rank
approximation $\inf_{\rank X\le r}\sum_{i,j}W_{ij}(M-X)_{ij}^2$ of a given matrix $M$ with
weights $W$, that for rank one it is NP-hard to find an approximate solution with objective function
accuracy less than $2^{-11}(mn)^{-6}$ when $M\in\{0,1\}^{m\times n}$ and $W\in\,]0,1]^{m\times n}$,
and less than $2^{-12}(mn)^{-7}$ when $M\in[0,1]^{m\times n}$ and $W\in\{0,1\}^{m\times n}$. In
\cref{thm:np} the matrix to be approximated is not given but ranges over the real matrices with
zeros outside the pattern $A$ and rows of squared norm at least $1$; hardness holds for every set
of admissible errors that contains $0$, in particular for error zero alone, and NP-hardness is stated for the multi-stack Turing machines of
Mathlib.

\section{Lean}\label{sec:lean}

{\raggedright The formal proofs are in the directory \path{batches/B0104} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev/batches/B0104}{\texttt{\rev}}, the commit at which
the batch was last changed. The file \path{batches/B0104/B0104/Statements/Main.lean} defines the
encoding $\enc$ and the language $\LS$ as \texttt{B0104.Statements.encInstance} and
\texttt{B0104.Statements.SupportRestrictedLang}, and the statements of
\cref{thm:sv,thm:rect,thm:np} as the propositions
\texttt{B0104.Statements.SingularValueCoverage}, \texttt{B0104.Statements.RectangleCoverage} and
\texttt{B0104.Statements.SupportRestrictedNPHard}. The singular values are
\texttt{LinearMap.singularValues} of Mathlib applied to \texttt{Matrix.toEuclideanLin}~$W$, and the
multi-stack Turing machines in polynomial time are \texttt{Turing.TM2ComputableInPolyTime} of
Mathlib. The file \path{batches/B0104/B0001/Statements/PNP.lean} defines NP-hardness as
\texttt{B0001.Statements.PNP.NPHard}. The file \path{batches/B0104/B0104/Verify.lean} proves the
three propositions as the theorems \texttt{B0104.R0242}, \texttt{B0104.R0243} and
\texttt{B0104.R0244} and prints their axioms. The directory \path{batches/B0104/B0016} holds
unchanged copies of files of batch \texttt{B0016}, and \path{batches/B0104/B0001} holds copies of
files of batch \texttt{B0001} converted for the present Lean and Mathlib versions, with no statement
changed. The batch is built with Lean~4 version~4.36.0 and Mathlib at commit
\texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}.\par}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\end{document}